\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts}
\usepackage[a4paper,textwidth=15cm,textheight=23.6cm,centering,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,needspace,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\allowdisplaybreaks
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\D}{\mathbb D}
\newcommand{\calC}{\mathcal C}
\newcommand{\calH}{\mathcal H}
\newcommand{\calB}{\mathcal B}
\hypersetup{pdftitle={Interpolation costs and product Carleson measures in the polydisc},
pdfauthor={Ziming Wang}}
\title{\bfseries Interpolation costs and product Carleson\\ measures in the polydisc}
\begin{document}
\maketitle
\vspace{-1.25cm}
\thispagestyle{plain}
\begingroup
\renewcommand\thefootnote{}
\endgroup
\begin{abstract}
Let $K_p$ be the least cost of simple interpolation in $H^p$ of the
polydisc. We prove that the open-set Carleson constant of the associated
atomic measure is at most $A_d K_p^{2p/(p-2)}$ for $2<p<\infty$,
where $A_d$ depends only on the dimension. Peng, Tang and Zheng
\cite{PTZ} proved the qualitative implication. The power is optimal in
every dimension $d\ge2$, even for finite sets with equal weights.
On these examples we estimate both simple and linear interpolation costs
uniformly as $p$ decreases to two. We also characterize the open-set
constant by a conditional entropy of product Poisson kernels.
\end{abstract}
\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Prescribing values on a sequence and estimating the values that arbitrary
functions take there are different problems. In the polydisc a sequence
may admit all normalized $\ell^2$ data even though the trace of some
Hardy space functions fails to be square summable. Above exponent two,
simple interpolation puts a restriction on the distribution of the
nodes. We ask how large the open-set Carleson constant of those nodes
can be for a given interpolation cost.

Write $\D$ for the unit disc and equip $\T=\R/\Z$ and its powers
with normalized Haar measure $m$. We identify angles $t$ with
$e^{2\pi i t}$. For $0<p<\infty$, $H^p(\D^d)$ consists of holomorphic
functions with finite radial norm or quasi-norm
$$
       \|f\|_{H^p}=\sup_{0<r<1}\|f(r\,\cdot)\|_{L^p(\T^d)}.
$$
For $p=\infty$ use the supremum norm.
Let $\Lambda=(z_i)$ be a nonempty finite or countable sequence of
distinct points in $\D^d$. Define
$$
  a_i=\prod_{j=1}^d(1-|z_{ij}|^2),\quad
  T_p f=(a_i^{1/p}f(z_i))_i,\quad
  K_p=\sup_{\|b\|_{\ell^p}\le1}\inf_{T_p f=b}\|f\|_{H^p}.
$$
Here $1/\infty=0$ and an empty infimum is infinite.
Simple interpolation means that every element of $\ell^p$ has a
preimage. The trace of an arbitrary $H^p$ function need not a priori
belong to $\ell^p$. For $p\ge1$ simple interpolation is equivalent
to $K_p<\infty$. Indeed, give the domain of the $\ell^p$ trace the
graph norm $\|f\|_{H^p}+\|T_pf\|_{\ell^p}$. This domain is complete
by continuity of point evaluations. The open mapping theorem applied
there proves the assertion. Let $L_p$ be the infimum of the norms
of bounded linear maps $S:\ell^p\to H^p$ such that $T_pS$ is the identity.
Thus $K_p\le L_p$.

Arcs in what follows may be taken open. For an arc $I\subsetneq\T$ of positive length, let $S(I)$ consist of
the points of positive modulus in $\D$ with direction in $I$ and
$1-|z|\le |I|$. Let $S(\T)=\D$. For a rectangle $Q=\prod_j I_j$
define $S(Q)=\prod_j S(I_j)$. For an open set $U\subset\T^d$ let
$S(U)$ be the union of $S(Q)$ for $Q\subseteq U$. We use the
open-set product Carleson constant
\begin{equation}\label{car}
   \calC=\sup_{\varnothing\ne U\subset\T^d\ {\rm open}}
                  \frac{1}{m(U)}\sum_{z_i\in S(U)}a_i .
\end{equation}
The whole torus is included. In particular a zero coordinate
requires a full circle in that factor.

Chang \cite{Chang} introduced the open-set condition for measures
on the bidisc. The distinction between the open-set test and the
test on single rectangles is essential here. In the examples below the
rectangular testing constants remain bounded while \eqref{car} grows.
We use Carleson's example \cite{Car} as a starting point. For a detailed
analysis of the rectangle construction in a different setting see
Blasco and Pott \cite[Section~2]{BP}.

Chalmoukis and Dayan \cite{CD} proved that in dimensions at least two,
for each $1\le p\le2$ there are simply interpolating sequences
whose trace is unbounded. They recorded the positive implication for
$4\le p<\infty$ and asked about $2<p<4$. Peng, Tang and Zheng
\cite[Theorem~1.1]{PTZ} obtained the open-set bound for all finite
$p>2$. For $p=\infty$ the implication goes back to Varopoulos, as
recalled in \cite{CD}.

For fixed $2<p<\infty$, the signed test of Peng, Tang and Zheng \cite[(3.3)]{PTZ} and
the strong maximal inequality already give the power $2p/(p-2)$,
with a constant that can depend on $p$. Section~\ref{signed} shows
that interpolating the kernel integrals already makes this deduction
uniform for $2<p\le3$. At the other end one may change to a Poisson kernel test.
To treat all exponents at once we insert a holomorphic factor in
the Poisson formula. The only
maximal estimate we then need is the one at exponent two.

Amar \cite[Theorem~1.3]{Amar} states the linear extension property
for interpolating sequences when $p\ge2$. For finite $p\ge2$ his
normalization by the $H^{p'}$ norms of the reproducing kernels is
equivalent to ours with constants depending on $d,p$. Indeed,
integration of \eqref{disc} in each coordinate gives
$\|K_{z_i}\|_{p'}\sim_{d,p} a_i^{-1/p}$ for the Szeg\H{o} kernel
$K_{z_i}(\zeta)=\prod_j(1-\overline z_{ij}\zeta_j)^{-1}$.
We estimate the norm of linear interpolation on a specified
class of sets. The proof below does not use this existence result.

\subsection{Main results}
Write $X\lesssim Y$ for $X\le C Y$ with a constant independent of
the sequence and of the number of points. Subscripts indicate
allowed dependence and $X\sim Y$ denotes two-sided comparison.
\begin{theorem}\label{main}
For each $d\ge1$ there is a finite constant $A_d$ such that
\begin{equation}\label{cost}
       \calC\le A_d K_p^{2p/(p-2)}\quad(2<p<\infty),
       \quad \calC\le A_d K_\infty^2 .
\end{equation}
For each fixed $d\ge2$ and $2<p<\infty$ no smaller power of $K_p$
works uniformly, even on finite sets of equal weights. In fact there
are such sets $\Lambda_N$ for even $N\ge8$ with $\#\Lambda_N\sim 4^N$ and
\begin{equation}\label{sharp}
       \calC(\Lambda_N)\sim\log N,\quad
       K_p(\Lambda_N)\sim_{d,p} L_p(\Lambda_N)
                    \sim_{d,p}(\log N)^{1/2-1/p}.
\end{equation}
\end{theorem}
We make no assertion of sharpness at $p=\infty$ or for $d=1$.
The upper estimate for $L_p$ will follow from a more general statement
for equal weights under the two geometric hypotheses in
Section~\ref{equal}. The lower test for $K_p$ uses no linear choice of interpolants. Proposition~\ref{linearuniform} gives
bounds for linear interpolation that also track the exponent $p$.
For each $p_*>2$ finite and all $1\le p\le p_*$, the two costs
on the sets in \eqref{sharp} are comparable to
$(\log N)^{\max(1/2-1/p,0)}$ with constants depending only on
$d,p_*$.

\medskip
\noindent\textit{A second description of the open-set constant.}
For $\zeta\in\T^d$ define
$$
 P_i(\zeta)=\prod_{j=1}^d\frac{1-|z_{ij}|^2}
                                  {|1-\overline z_{ij}\zeta_j|^2},
 \quad w_i=a_iP_i .
$$
For finite nonempty index sets $J$ write
$A_J=\sum_{i\in J}a_i$, $W_J=\sum_{i\in J}w_i$ and set
$$
 \calH_J=\frac{1}{A_J}\int W_J
                \sum_{i\in J}\frac{w_i}{W_J}\log\frac{W_J}{w_i}\dd m .
$$
This is the conditional entropy of an index given a boundary point,
for the joint law $w_i\dd m/A_J$. All logarithms are natural.
\begin{theorem}\label{entropy}
For $0<q<2$ let
$$
 \beta=1-q/2,\quad
 \calB_q=\inf_J\frac1{A_J}\int\left(\sum_{i\in J} w_i^{2/q}\right)^{q/2}\dd m .
$$
Then
\begin{equation}\label{equiv}
                \calC\sim_d \calB_q^{-1/\beta}
                         \sim_d \exp\left(\sup_J\calH_J\right)
\end{equation}
with constants independent of $q$. The comparisons allow infinite
values and require no interpolation hypothesis. The normalized
quantity $\calB_q^{-1/\beta}$ is nondecreasing in $q$ and has
limit $\exp(\sup_J\calH_J)$ as $q$ tends to two.
\end{theorem}
The identity for a single node underlying this limit is
$\int w_i\log w_i\dd m=0$. It follows from the harmonicity of the
logarithms of the one-variable kernel factors. The entropy therefore
measures overlap of the kernels, without an additional contribution
from the individual scales of the points.

\subsection{Organization}
We prove Theorem~\ref{entropy} in Section~\ref{poisson}. The signed
tests in Section~\ref{signed} then give \eqref{cost}, including its
endpoint at infinity. Section~\ref{equal} treats bounded linear
interpolation on finite sets and gives a general lower bound for
its cost. Section~\ref{walk} constructs the sets in \eqref{sharp}.

\subsection{Notation}
We use the following conventions throughout.
\begin{itemize}
\item $K_p$, $L_p$ and $\calC$ refer to the current sequence.
The expression $K_\infty$ uses bounded data without weights.
\item We denote by $J$ a nonempty finite subfamily of indices
and use $m$ also for the normalized measure on each circle.
\item Independent signs take the two values $1,-1$ with equal
probabilities. Inner products in $H^2$ are linear in the first variable.
\end{itemize}

\section{The open-set constant and the Poisson weights}\label{poisson}
\subsection{A maximal estimate}
Let $M$ be the uncentered strong maximal operator on $\T^d$, using
products of arcs. We use $\|M\|_{L^t\to L^t}\le B_{d,t}$ for $1<t<\infty$.
Indeed $M$ is dominated by successive one-dimensional maximal
operators, each bounded by Fubini and the Hardy--Littlewood theorem.
If $x$ is circular distance to the direction of $z\in\D$ and
$h=1-|z|$, then
\begin{equation}\label{disc}
              (h+x)/2\le |1-\bar z\zeta|\le 2\pi(h+x).
\end{equation}
For $|z|<1/2$ use $h>x$ in the lower bound, with arbitrary direction
at zero. Otherwise use $|1-\bar z\zeta|^2=h^2+4|z|\sin^2(\pi x)$.

Suppose $z_i\in S(U)$ for $i\in J$. Fix $Q_i=\prod_j I_{ij}\subset U$
with $z_i\in S(Q_i)$. Given $\zeta$, enlarge each arc to contain
$\zeta_j$ with length at most $|I_{ij}|+2x_j$, where $x_j$ is
the distance to the direction of $z_{ij}$. A full circle stays
unchanged. From \eqref{disc} and $1-|z_{ij}|\le |I_{ij}|$,
$$
 \sqrt{w_i(\zeta)}
     \le 8^d\prod_{j=1}^d\frac{|I_{ij}|}{|I_{ij}|+2x_j}
     \le 8^d M\one_U(\zeta).
$$
In fact the one-variable square root is at most $4h/(h+x)$,
and $h/(h+x)\le2|I|/(|I|+2x)$. The rectangle after enlargement
contains $Q_i$, so its average of $\one_U$ is bounded below by
the product of the corresponding length ratios. We take limits
if an endpoint is involved.
In particular, with $A_d=64^d B_{d,2}^2$,
$$
             \int \max_{i\in J} w_i\dd m\le A_d m(U).
$$
Since $2/q>1$, factoring out a maximum and using H\"older gives
\begin{align}
 \int\left(\sum_{i\in J}w_i^{2/q}\right)^{q/2}\dd m
 &\le\int(\max_{i\in J}w_i)^\beta W_J^{1-\beta}\dd m\notag\\
 &\le (A_d m(U))^\beta A_J^{1-\beta}.                     \label{openmax}
\end{align}
Taking finite subfamilies exhausting the nodes in each tent yields
$\calC\le A_d\calB_q^{-1/\beta}$.

\subsection{Product Poisson embedding}
For $1<t<\infty$ we need
\begin{equation}\label{embed}
       \sum_i a_i |P[\phi](z_i)|^t\lesssim_{d,t}
                   \calC\|\phi\|_t^t,\quad
       P[\phi](z_i)=\int P_i\phi\dd m .
\end{equation}
Take $R_i$ to be the product of the open arcs about the node
directions with radii $1-|z_{ij}|$, using the full circle once
the radius reaches $1/2$. In one coordinate, let $I_l$ be the
corresponding arc of radius $2^l h$ with this saturation.
The one-dimensional Poisson kernel is bounded by
$$
           64\sum_{l\ge0}2^{-l}|I_l|^{-1}\one_{I_l}.
$$
Indeed, use \eqref{disc} and the first arc containing the boundary
point. For $l\ge1$ one has $x\ge 2^{l-1}h$ and $|I_l|\le2^{l+1}h$.
Taking products shows that
$P[|\phi|](z_i)\le128^d M\phi(\zeta)$ at every $\zeta\in R_i$.
Consequently $|P[\phi](z_i)|>u$ implies
$R_i\subset\{M\phi>u/128^d\}$, an open set. Since $z_i\in S(R_i)$,
\eqref{car} bounds the mass of these indices by $\calC$ times
the measure of the open set. Integration against $tu^{t-1}\dd u$
and the maximal bound give \eqref{embed}.

\subsection{Uniformity in the square function exponent}
A special feature of these weights is
\begin{equation}\label{balanced}
                     \int w_i\log w_i\dd m=0 .
\end{equation}
Indeed $\log w_i$ is the sum of the boundary values of the
harmonic functions
$2\log(1-|z_{ij}|^2)-2\log|1-\overline z_{ij}z|$,
each of which vanishes at $z=z_{ij}$.
Integrating with the product Poisson kernel gives \eqref{balanced}.

Assume first that $\calC<\infty$. By \eqref{embed} at $t=2$,
duality and Cauchy--Schwarz,
$$
 \|W_J\|_2^2\lesssim_d A_J\calC .
$$
Indeed for $\phi\in L^2$ one has
$$
 \left|\int W_J\phi\dd m\right|=
 \left|\sum_{i\in J}a_i P[\phi](z_i)\right|
 \le A_J^{1/2}\left(\sum_{i\in J}a_i|P[\phi](z_i)|^2\right)^{1/2}
 \le A_J^{1/2}(C_d\calC)^{1/2}\|\phi\|_2 .
$$
Using \eqref{balanced} and Jensen's inequality for the probability
measure $W_J\dd m/A_J$,
$$
    \calH_J=\frac1{A_J}\int W_J\log W_J\dd m
          \le \log\left(\frac{\int W_J^2\dd m}{A_J}\right)
          \le \log(C_d\calC).
$$
Pointwise write $s_i=w_i/W_J$. Jensen's inequality gives
$$
  \left(\sum_i s_i^{2/q}\right)^{q/2}
  =\left(\sum_i s_i\exp((2/q-1)\log s_i)\right)^{q/2}
  \ge \exp\left(\beta\sum_i s_i\log s_i\right),
$$
where the sums run over $J$. A second application of Jensen's
inequality with the same probability measure gives
$\calB_q\ge\exp(-\beta\sup_J\calH_J)$.
Together with \eqref{openmax} this proves \eqref{equiv}.
For $\calC=\infty$, \eqref{openmax} gives $\calB_q=0$, and
the last Jensen inequality gives $\sup_J\calH_J=\infty$.

\subsection{Limits of the normalized square functions}
Set $\calB_0=\inf_J A_J^{-1}\int\max_{i\in J}w_i\dd m$.
We now prove the limit at two in Theorem~\ref{entropy} and the
companion identity
$$
        \lim_{q\downarrow0}\calB_q^{-1/(1-q/2)}=\calB_0^{-1}.
$$
For fixed $J$ write $s_i=w_i/W_J$, $\dd\mu=W_J\dd m/A_J$ and
$$
 D_J(\beta)=\int\|s\|_{\ell^{1/(1-\beta)}}\dd\mu
    \quad(0\le\beta\le1),
$$
using the maximum at $\beta=1$. For fixed $J$ and $0<\beta<1$,
the number $-\beta^{-1}\log D_J(\beta)$ is the Arimoto--R\'enyi
conditional entropy of order $1/(1-\beta)=2/q$ for the index given
the boundary point. See Sason and Verd\'u~\cite{SV} for this entropy
and its monotonicity. We give the short argument to make explicit
how the supremum over $J$ enters the limit.
H\"older's inequality on the
indices and then on the probability space gives logarithmic
convexity in $\beta$. Since $D_J(0)=1$,
$\beta^{-1}\log D_J(\beta)$ is nondecreasing. Consequently
$D_J(\beta)^{-1/\beta}$ and its supremum over $J$ are nonincreasing
in $\beta$. The latter supremum equals $\calB_q^{-1/\beta}$ for
$q=2(1-\beta)$, $0<\beta<1$.

For each fixed $J$ the $s_i$ are strictly positive and continuous
on the compact torus. We may differentiate under the integral
and obtain $D_J'(0)=\int\sum_i s_i\log s_i\dd\mu=-\calH_J$.
It follows that
$$
 \lim_{\beta\downarrow0}\sup_J D_J(\beta)^{-1/\beta}
       =\sup_J\lim_{\beta\downarrow0} D_J(\beta)^{-1/\beta}
       =\exp(\sup_J\calH_J).
$$
The exchange follows by monotonicity, since both sides take
the supremum over $J$ and over $0<\beta<1$.
At the other endpoint $D_J(\beta)\ge D_J(1)$ for each $J$.
Conversely, testing a fixed $J$ and using dominated convergence gives
$\limsup_{\beta\uparrow1}\inf_I D_I(\beta)\le D_J(1)$.
Taking the infimum in $J$ now gives $\calB_q\to\calB_0$ as $q\downarrow0$,
which proves the stated identity also when $\calB_0=0$.

\section{Signed interpolation tests}\label{signed}
\subsection{A direct consequence of the earlier sign test}
First let $2<p<\infty$, $q=p/(p-1)$ and suppose $K_p<\infty$.
Write $v_i=a_i K_{z_i}$, so $|v_i|^2=w_i$. The signed lower
estimate of \cite[(3.3)]{PTZ} gives
$$
 K_p^{-q}A_J\le
 \E_\epsilon\left\|\sum_{i\in J}\epsilon_i v_i\right\|_q^q .
$$
For completeness, prescribe the values $\epsilon_i$ on $J$ and
zero elsewhere. If $K>K_p$, a corresponding $f$ has norm at most
$K A_J^{1/p}$. Pairing its radial dilates with $\sum\epsilon_i v_i$
and passing to the limit gives a pairing of size $A_J$, by reproduction
at the finitely many points. H\"older's inequality followed by
$K\downarrow K_p$ gives the displayed lower bound for every choice
of signs. By the second moment in the signs, the expectation is
at most $\int(\sum|v_i|^2)^{q/2}\dd m$. Factoring out
$\max_i|v_i|^{2-q}$ before raising to $q/2$, as in the proof of
\cite[Lemma~3.1]{PTZ}, gives the upper bound
$$
 \left(\int\max_{i\in J}|v_i|^q\dd m\right)^\beta
 \left(\sum_{i\in J}\int |v_i|^q\dd m\right)^{1-\beta}.
$$
For $z_i\in S(U)$ the first integral is $O_{d,q}(m(U))$ by
$|v_i|\le8^d M\one_U$ and the strong $L^q$ maximal inequality.
The sum of the integrals is $O_{d,q}(A_J)$ by \eqref{disc}.
This gives $\calC\lesssim_{d,p} K_p^{2p/(p-2)}$ for fixed $p$.

When $3/2\le q<2$ the deduction can be made uniform.
Indeed $0\le M\one_U\le1$, so the first integral is at most
$C_d m(U)$ by the maximal inequality at $3/2$. For the other
integrals use $\int|v_i|^2\dd m=a_i$ and H\"older to obtain
$$
 \int|v_i|^q\dd m
 \le\left(\int|v_i|^{3/2}\dd m\right)^{4-2q}
       a_i^{2q-3}\le C_d^{4\beta}a_i.
$$
The combined loss remains bounded after taking the $1/\beta$ power.
For $q$ tending to one the maximal bound above is no longer uniform.
One can complete this argument for $1\le q\le3/2$ by pairing
the same interpolants with $w_i$ in place of $v_i$ and using Poisson
reproduction. Indeed with $w_*=\max_{i\in J}w_i\le4^d$,
$$
 \left(\sum_{i\in J}w_i^2\right)^{q/2}
 \le w_*^{q/2}W_J^{q/2}
 \le 4^{d(q-1)} w_*^{\beta}W_J^{1-\beta}.
$$
After integration, use $\int w_*\dd m\le A_d m(U)$ and
$(q-1)/\beta\le2$. Thus the power bound with a dimension-dependent
constant can also be obtained by splitting the range of exponents.
We next give one choice of test for the whole range, with the same
$A_d$ as in \eqref{openmax}.

\subsection{An analytic factor}
Let $2<p\le\infty$ and $1/q+1/p=1$. At each point use
$$
 G_i(z)=\prod_{j=1}^d\left(\frac{1-\overline z_{ij}z_j}
                                  {1-|z_{ij}|^2}\right)^{2/p},
$$
taking the branch from the right half-plane in each coordinate.
For fixed $i$ the function is bounded and holomorphic,
$G_i(z_i)=1$, and $|w_iG_i|=w_i^{1/q}$ on $\T^d$.
Applying the product Poisson formula to $f(r\,\cdot)G_i$ gives
$$
           a_i f(r z_i)=\int f(r\zeta) w_i(\zeta)G_i(\zeta)\dd m(\zeta).
$$
This identity also holds for $p=\infty$ with $G_i=1$.

Suppose $K_p$ is finite. For any signs $\epsilon_i\in\{-1,1\}$ on
$J$ interpolate the data $b_i=\epsilon_i a_i^{1/p}$ there and
zero elsewhere, with $\|f\|_{H^p}\le K A_J^{1/p}$ for any
$K>K_p$. Multiply the last identity by $\epsilon_i$, sum in $J$,
use H\"older and let $r\uparrow1$. This gives
\begin{equation}\label{signedpair}
               A_J\le K A_J^{1/p}
                     \left\|\sum_{i\in J}\epsilon_i w_iG_i\right\|_q .
\end{equation}
Raise to the $q$th power and average over independent uniform signs.
Since $q\le2$, the second sign moment gives
$$
    K^{-q}A_J
    \le \E_\epsilon\left\|\sum_{i\in J}\epsilon_i w_iG_i\right\|_q^q
    \le \int\left(\sum_{i\in J} w_i^{2/q}\right)^{q/2}\dd m .
$$
Thus $\calB_q\ge K_p^{-q}$. The first part of Theorem~\ref{main}
follows from $\calC\le A_d\calB_q^{-1/\beta}$, since $q/\beta=2p/(p-2)$ for finite $p$ and $q/\beta=2$ at infinity.

\subsection{Partial sign tests}
As in \cite[Proposition~5.1]{PTZ}, data outside $J$ play no role in
\eqref{signedpair}. If for every $J$ at least a proportion $\tau>0$
of the signs admit interpolants of norm at most $K A_J^{1/p}$ on
$J$, the same proof gives
$$
                 \calC\le A_d(\tau^{-1}K^q)^{1/\beta}.
$$
If the infimal costs $m_\epsilon$ of interpolating the signs on $J$
satisfy $\E_\epsilon m_\epsilon^t\le K^t A_J^{t/p}$ for some
$t>0$, the same conclusion holds with $\tau=1$. In fact
\eqref{signedpair} gives the lower bound $A_J^q m_\epsilon^{-q}$
for the $q$th power of the norm there. Jensen gives
$\E_\epsilon m_\epsilon^{-q}\ge K^{-q} A_J^{-q/p}$.
These finite tests control \eqref{car} without requiring surjectivity of
the infinite trace. Point interpolation on a finite set can be
achieved by polynomials, so each $m_\epsilon$ is finite, and continuity
of evaluation gives $m_\epsilon>0$.

\section{Linear interpolation at equal weights}\label{equal}
\subsection{A synthesis operator}
Fix $2<p<\infty$. For two nodes write
$$
 \gamma_{im}=\prod_{j=1}^d
     \frac{\sqrt{(1-|z_{ij}|^2)(1-|z_{mj}|^2)}}
                   {1-\overline z_{ij}z_{mj}} .
$$
These are inner products of normalized Szeg\H{o} kernels, in the
convention linear in the first variable. Assume
\begin{equation}\label{columns}
      |\gamma_{im}|\le\rho<1\quad(i\ne m),\quad
      \sup_m\sum_{i\ne m}|\gamma_{im}|^2\le\Delta<\infty .
\end{equation}

\begin{theorem}\label{linear}
For finite $\Lambda$ satisfying \eqref{columns} with all $a_i$ equal,
$$
          \calC^{1/2-1/p}\lesssim_d K_p\le L_p
                  \lesssim_{d,p,\rho,\Delta}\calC^{1/2-1/p}.
$$
\end{theorem}
Chalmoukis and Dayan \cite{CD} used high powers of kernels to
construct a right inverse on finite subsets of the bidisc for
$1\le p\le2$ under these hypotheses. We use the same idea for the
interpolation matrix. For larger exponents the synthesis estimate
will use a product square function.

Choose a fixed integer $M_0\ge4$ so large that
$\rho^{M_0-2}\Delta<1/2$ and define
$$
   \psi_i(z)=\prod_{j=1}^d\left(
       \frac{1-|z_{ij}|^2}{1-\overline z_{ij}z_j}
                         \right)^{M_0}.
$$
For $a_i=a$ the matrix $V_{mi}=\psi_i(z_m)$ has entries
$\gamma_{im}^{M_0}$. Since $|\gamma_{im}|=|\gamma_{mi}|$, both off-diagonal sums
of moduli are bounded by $\rho^{M_0-2}\Delta$. Thus $V-I$ has
operator norm less than $1/2$ on $\ell^1$ and $\ell^\infty$, and
also on every intermediate $\ell^p$ by interpolation. The Neumann
series gives $\|V^{-1}\|_{\ell^p\to\ell^p}\le2$ throughout.
To prove the theorem it remains to show
\begin{equation}\label{synthesis}
       \left\|\sum_i c_i\psi_i\right\|_{H^p}
       \lesssim_{d,p,\rho,M_0}
          \calC^{1/2-1/p}\left(\sum_i a_i |c_i|^p\right)^{1/p}.
\end{equation}
Indeed, use $c=a^{-1/p}V^{-1}b$ to obtain a linear interpolant
for $b$. The first inequality of the theorem follows from \eqref{cost}.

\subsection{Frequency projections of a kernel power}
Use a smooth dyadic resolution of the nonnegative frequencies on
$\T$. Denote by $D_l$ its multiplier at scale $2^l$ for $l\ge0$.
For $l\ge1$ the symbol is $\varphi(n/2^l)$ with $\varphi$ smooth
supported on $[1/2,2]$. The low projection has bounded support and includes zero. One may
take $\varphi(t)=\chi(t)-\chi(2t)$ for $t>0$, where $\chi$ is one
on $[0,1]$ and zero from two onwards, with the low symbol $\chi(n)$.
Take all symbols to be zero on negative frequencies.
Let $h=1-|z|$ and $2^{-k-1}<h\le2^{-k}$.
For
$$
 \psi_z(\zeta)=\left(\frac{1-|z|^2}{1-\bar z\zeta}\right)^{M_0}
$$
we have
\begin{equation}\label{band}
  |D_l\psi_z(\zeta)|\lesssim_{M_0}
        2^{-|l-k|}\frac{(1-|z|^2)^2}{|1-\bar z\zeta|^2}.
\end{equation}

Indeed, suppose first $|z|\ge1/2$ and $l\ge1$. Write $L=2^l$
and remove the angular phase from the coefficients. They become
$$
              (1-|z|^2)^{M_0}\binom{n+M_0-1}{M_0-1}|z|^n\varphi(n/L).
$$
Their absolute sum is $O_{M_0}((hL)^{M_0} e^{-c hL})$. The sum
of the absolute second differences admits the same bound times
$L^{-2}$ after decreasing $c>0$. In fact extend the binomial
coefficient as a polynomial and bound the second differences
by integrals of the second derivative. Two derivatives on the
polynomial, exponential and cutoff cost at most
$C_{M_0} L^{-2}(1+hL)^2$ relative to the bound obtained with
the polynomial majorized by $C_{M_0}L^{M_0-1}$, since
$|\log |z||\le2h$. Absorb the extra polynomial into the exponential.
Two summations by parts thus give
$$
            |D_l\psi_z(\zeta)|
                 \lesssim_{M_0}(hL)^{M_0}e^{-c hL}(1+Lx)^{-2},
$$
where $x$ is angular distance. The weight in \eqref{band} is
comparable to $(1+x/h)^{-2}$ by \eqref{disc}. The ratio of the
last bound to this weight is at most a constant times
$(hL)^{M_0-2}$ for $hL\le1$, and is $O_{M_0}((hL)^{-1})$
otherwise. This proves \eqref{band}. For $l=0$ the coefficients
are $O_{M_0}(h^{M_0})$ and the weight is bounded below by $h^2$.
When $|z|<1/2$ the coefficients decay exponentially up to a
polynomial factor and $k=0$. This includes $z=0$.

\subsection{The product square function}
Group the points by their vectors $k$ of the preceding scales,
writing $\Lambda_k$ for one group. Then
\begin{equation}\label{density}
                   \sup_k\sum_{i\in\Lambda_k}w_i(\zeta)
                                  \lesssim_{d,\rho}1 .
\end{equation}
To see this, partition the angular coordinate $j$ into arcs
of length $2^{-k_j}$. Each grid rectangle contains only a bounded
number of points of $\Lambda_k$, counted by their directions.
Indeed subdivide the radial and angular intervals in each
coordinate into intervals of length at most $\eta 2^{-k_j}$.
Within each resulting cell the pseudohyperbolic distance in
each coordinate is at most $C\eta$ by the lower bound on $h$.
Thus $|\gamma_{im}|\ge(1-C^2\eta^2)^{d/2}>\rho$ for small
enough $\eta$ if a cell contains two points. This contradicts
\eqref{columns}. The directions at zero may be assigned arbitrarily.
Summing the product of inverse squares in the grid distances from
$\zeta$, with one added to each distance, proves \eqref{density}.

For $\mathcal D_l=\bigotimes_j D_{l_j}$, use
\eqref{band}, \eqref{density} and Cauchy--Schwarz to obtain
$$
 \left|\mathcal D_l\sum_i c_i\psi_i\right|
     \lesssim_{d,\rho,M_0}\sum_k 2^{-\|l-k\|_1}
                     \left(\sum_{i\in\Lambda_k}|c_i|^2w_i\right)^{1/2}.
$$
Taking the $\ell^2$ norm in $l$ and applying Young's inequality
bounds the square function by a constant times
$(\sum_i |c_i|^2 w_i)^{1/2}$.
The product Littlewood--Paley inequality now gives
$$
 \left\|\sum_i c_i\psi_i\right\|_p
          \lesssim_{d,p,\rho,M_0}
              \left\|\sum_i |c_i|^2 w_i\right\|_{p/2}^{1/2}.
$$
For clarity, the square function upper estimate follows by taking
independent signs for the scales in each coordinate. The randomized
tensor product has uniformly bounded $L^p$ norm as an operator by
the one-dimensional Marcinkiewicz multiplier theorem and Fubini,
since the signed symbols have bounded variation on each dyadic
interval uniformly. Iterated Khintchine inequalities give the
square function estimate, first with finitely many scales.
For the reverse estimate used here take real cutoffs
$\widetilde D_l$ equal to one on the supports of $D_l$ with the
same bounded overlap property. With tensor products denoted by
$\widetilde{\mathcal D}_l$, a polynomial $F$ with nonnegative
frequencies satisfies
\begin{equation*}
 |\langle F,g\rangle|
 =\left|\sum_l\langle\mathcal D_lF,\widetilde{\mathcal D}_l g\rangle\right|
 \le\int\left(\sum_l|\mathcal D_lF|^2\right)^{1/2}
       \left(\sum_l|\widetilde{\mathcal D}_l g|^2\right)^{1/2}\dd m .
\end{equation*} Apply H\"older and the upper estimate at $p'$ to the second
factor. Duality proves the reverse inequality. Our finite sums are holomorphic beyond the closed polydisc, so their Taylor polynomials converge uniformly there.
The preceding estimates pass to the limit and the boundary and Hardy
norms agree.

For nonnegative $\phi$ of unit norm in $L^t$ with $t=p/(p-2)$,
H\"older and \eqref{embed} give
\begin{align*}
 \int\phi\sum_i |c_i|^2 w_i\dd m
     &=\sum_i a_i|c_i|^2 P[\phi](z_i)\\
     &\le\left(\sum_i a_i|c_i|^p\right)^{2/p}
                   \left(\sum_i a_i |P[\phi](z_i)|^t\right)^{1/t}\\
     &\lesssim_{d,p}\calC^{1/t}
                      \left(\sum_i a_i|c_i|^p\right)^{2/p}.
\end{align*}
This proves \eqref{synthesis} and completes Theorem~\ref{linear}.

\subsection{Dependence of the linear cost on the exponent}
\begin{proposition}\label{linearuniform}
For every sequence of nodes and $2\le p<\infty$,
\begin{equation}\label{lowerlinear}
 L_p\gtrsim_d\calC^{1/2-1/p}\sqrt{\min(p,\calC)},\quad
 L_\infty\gtrsim_d\calC.
\end{equation}
At $p=2$ we interpret the zeroth power as one, even for
$\calC=\infty$. For finite equal-weight sets satisfying
\eqref{columns} and any fixed $2<p_*<\infty$, uniformly in
$1\le p\le p_*$,
\begin{equation}\label{linnear}
       K_p\sim L_p\sim \calC^{\max(1/2-1/p,0)}
\end{equation}
with constants depending only on $d,\rho,\Delta,p_*$.
\end{proposition}

\begin{proof}
First take $2\le p<\infty$, let $q=p/(p-1)$ and suppose that
$S$ is a bounded linear interpolating map of norm $L$. Denote by
$e_i$ the standard coordinate vectors and set
$\phi_i=a_i^{1/p}Se_i$. Then $\phi_i(z_j)=\delta_{ij}$.
Fix $U,J$ as in \eqref{openmax}. For $0<r<1$ write
$$
     H_r(\zeta)=\left(\E_\epsilon\left|
              \sum_{i\in J}\epsilon_i\phi_i(r\zeta)\right|^p\right)^{1/p}.
$$
Linearity gives $\|H_r\|_p\le L A_J^{1/p}$.
For each $\zeta$ and each partition into $k=\lfloor p\rfloor$
groups, allowing empty groups, we have
\begin{equation}\label{signgroups}
 H_r(\zeta)\gtrsim
   \sum_{l=1}^k\left(\sum_{i\in J_l}
                         |\phi_i(r\zeta)|^2\right)^{1/2}
\end{equation}
with an absolute constant. Indeed, apply one additional independent
random sign $\delta_l$ to each group. The products
$(\delta_l\epsilon_i)_{i\in J_l,\,1\le l\le k}$ have the original
joint law. For fixed original signs write
$v_l=\sum_{i\in J_l}\epsilon_i\phi_i(r\zeta)$. By considering
the real and imaginary parts, one choice of the group signs gives
$|\sum_l\delta_l v_l|\ge\frac12\sum_l|v_l|$.
That choice has probability $2^{-k}$, so taking the $p$th root
costs a factor at most two. Therefore
$$
 H_r(\zeta)\ge \tfrac14
      \left(\E_\epsilon\left(\sum_l|v_l|\right)^p\right)^{1/p}
      \ge \tfrac14\sum_l \E_\epsilon |v_l| .
$$
The first-moment Khintchine inequality now gives \eqref{signgroups}.

We may choose the partition separately at every point because
\eqref{signgroups} holds for all partitions of the finite set with
the same left hand side. At the fixed point $\zeta$ assign the weights $w_i^{2/q}$ successively
to a group of currently smallest total weight. Each group has final
weight at most the overall mean per group plus the largest weight,
as is seen at its last assignment. Combining Cauchy--Schwarz in
each group with \eqref{signgroups} and $k\ge p/2$ yields
$$
 \sum_{i\in J}|\phi_i(r\zeta)|w_i^{1/q}
      \lesssim H_r(\zeta)
      \left((\max_{i\in J}w_i)^{1/q}
           +p^{-1/2}\left(\sum_{i\in J}w_i^{2/q}\right)^{1/2}\right).
$$
Only the total weight and the largest weight occur on the right.

Use the analytic factor from Section~\ref{signed} with each $\phi_i$
and sum the resulting integral identities. Take absolute values,
apply H\"older and then let $r\uparrow1$. Since
$\int\max_{i\in J}w_i\dd m\le A_d m(U)$, we obtain from \eqref{openmax}
$$
 A_J\lesssim_d L A_J^{1/p}
 \left(m(U)^{1/q}+p^{-1/2}m(U)^{1/q-1/2} A_J^{1/2}\right).
$$
At $q=2$ the second term uses $\int W_J\dd m=A_J$ directly.
Writing $C_J=A_J/m(U)$, we have
$$
 L\gtrsim_d \frac{C_J^{1-1/p}}{1+\sqrt{C_J/p}}
    \ge \tfrac12 C_J^{1/2-1/p}\sqrt{\min(p,C_J)} .
$$
Taking the supremum over finite $J$ and $U$ and then the infimum
over $S$ proves the estimate for finite $p$.
At $p=\infty$ use $\phi_i=Se_i$.
At each point choose coefficients of modulus one to align the finitely
many values. This gives $\sum_{i\in J}|\phi_i(r\zeta)|\le L$ pointwise.
Integration against $\max_{i\in J}w_i$ gives $A_J\le L A_d m(U)$
after taking the radial limit. This proves \eqref{lowerlinear}.

For \eqref{linnear}, use the same map
$b\mapsto\sum_i(V^{-1}b)_i\psi_i$ for all exponents. Its input
consists of actual function values, with norm
$\|b\|_{\ell^p(a)}=(\sum_i a_i|b_i|^p)^{1/p}$, and its output
is measured in $L^p(\T^d)$. These are the required norms since the
data change $b_i\mapsto a_i^{1/p}b_i$ is isometric and the
sums are holomorphic past the closed polydisc.
At $p=1$ use $|\psi_i|=w_i^{M_0/2}\lesssim_{d,M_0} w_i$,
as $w_i\le4^d$. At $p=2$ integrate the square function estimate
directly using $\int w_i\dd m=a_i$. Both bounds include the uniform
matrix inverse estimate, valid on the weighted spaces by equality
of the weights. At $p=p_*$ use \eqref{synthesis}. Riesz--Thorin
interpolation on $[1,2]$ and $[2,p_*]$ gives the uniform upper
bound in \eqref{linnear}. For $p>2$ the lower bound follows from
\eqref{cost}, since $A_d$ is independent of $p$.
For $1\le p\le2$ the same Poisson identity with the analytic
factor gives
$$
 a_i |f(z_i)|\le \|f\|_{H^p}a_i^{1-1/p},
$$
where at $p=1$ one uses $\|w_iG_i\|_\infty=1$.
Thus $K_p\ge1$ by testing one coordinate. This proves the proposition.
\end{proof}

\section{An equal-area family in the bidisc}\label{walk}
\subsection{The rectangles}
To see the optimality of the exponent in \eqref{cost}, one can
use the equal-area families of Chalmoukis and Dayan \cite{CD} based on
Carleson's example \cite{Car}. We give a construction to keep
track of the cardinality and both bounds for $\calC$ in
\eqref{sharp}. We use the passage from rectangles to nodes of \cite{CD}.

Fix an even integer $N\ge8$. Read the base four digits of a
uniform point $(x,y)$ on $\T^2$ as pairs of signs by a fixed
bijection from $\{0,1,2,3\}$ onto $\{-1,1\}^2$.
Use the half-open grid convention. Write $X_j$ for the pair
given by digit $j$ of $x$ and $Y_j$ for the pair given by digit
$N+1-j$ of $y$, $1\le j\le N$. These vectors are independent
and uniform. For $\lceil N/4\rceil\le k\le N/2$ take the grid
of rectangles of side lengths $4^{-k}$ and $4^{-(N-k)}$.
Keep precisely those on which
\begin{equation}\label{hit}
                    \sum_{j\le k}X_j+\sum_{j>k}Y_j=0 .
\end{equation}
This test is determined by the rectangle. Each side $I$ contributes
one coordinate $\sqrt{1-|I|}\,e^{2\pi i\theta_I}$ of the node,
where $\theta_I$ is its midpoint. Thus the weight is $4^{-N}$.

At each scale the probability of \eqref{hit} is
$(2^{-N}\binom{N}{N/2})^2\sim N^{-1}$. Consequently the sum of
the areas of all retained rectangles is comparable to one,
and $\#\Lambda_N\sim4^N$. We use only the elementary bounds for
central binomial coefficients.

\subsection{Separation and column bounds}
For a base four grid rectangle fixing the first $i$ and $j$ digits
of $x$ and $y$, only scales with $i\le k\le N-j$ can contribute
rectangles contained in it. At each such scale the test
\eqref{hit} leaves $N-i-j$ independent sign pairs after conditioning
on these digits. The probability of any prescribed sum is
$O(1/(N-i-j+1))$ by the central binomial bound. Thus the sum of
the areas of the retained rectangles contained in any grid
rectangle is at most a constant times its area.

This implies
\begin{equation}\label{box}
              \sum_{z_i\in S(Q)}a_i\lesssim m(Q)
                    \quad\text{for every rectangle }Q.
\end{equation}
Indeed, for a coordinate in the tent of an arc $I$ the corresponding
grid side has length $t$ satisfying $t\le2(1-\sqrt{1-t})\le2|I|$,
and its midpoint is in $I$. Use the smallest base four mesh at least
$\min(1,2|I|)$. The grid side lies in a cell meeting $I$, with only
a bounded number of cells needed and each of length at most $8|I|$.
Take products and apply the grid estimate.

If two corresponding grid side lengths $t,t'$ differ, their ratio
or its reciprocal is at least four. The normalized kernel inner
product in this coordinate has modulus at most
$2\sqrt{tt'}/(t+t')\le4/5$. If lengths agree in both coordinates,
the two distinct rectangles have midpoints separated by at least
$t$ in some coordinate. In that coordinate $t\le1/2$ and the
square of the denominator in the inner product is at least
$t^2+16(1-t)t^2$. This gives the first bound in \eqref{columns}.

For the second fix a node $z_m$ with grid side lengths $t_1,t_2$.
Group each other node according to the least $l_j\ge0$ such that
its corresponding side length and angular distance to $z_{mj}$
are both at most $2^{l_j}t_j$ for $j=1,2$.
These nodes belong to a product tent with base side lengths
$O(2^{l_j}t_j)$. Also
$$
                  |\gamma_{im}|^2\lesssim
                        a_i\prod_{j=1}^2\frac{2^{-2l_j}}{t_j}.
$$
Indeed each denominator is bounded below by a constant times
the maximum of both lengths and the angular distance, by the
disc estimate \eqref{disc} with the product of the radii.
Apply \eqref{box} in each group and sum $O(2^{-l_1-l_2})$.
Thus \eqref{columns} holds uniformly in $N$.

\subsection{The area of the union}
Let $W_k=\sum_{j\le k}(X_j-Y_j)$ and $H=\sum_{j>N/2}Y_j$.
Given all $X_j,Y_j$ with $j\le N/2$, a hit requires the independent
variable $H$ to belong to
$$
              \left\{-W_k-\sum_{j\le N/2}Y_j:0\le k\le N/2\right\}.
$$
Each atom of $H$ is $O(1/N)$. We bound the expected number
of distinct sites of $W_k$ up to time $N/2$.
Conditionally on the first visit to a given site at time
$k\le N/2$, the expected number of visits there from $k$
through $k+N/2$ is
$$
             \sum_{r=0}^{N/2}
                \left(4^{-r}\binom{2r}{r}\right)^2\gtrsim\log N .
$$
This follows by independence of the subsequent steps and the
return probability for the sum of $2r$ independent sign pairs.
There are only $N+1$ visits through time $N$, so summing over
sites proves that the expected range through $N/2$ is
$O(N/\log N)$. The union of the retained rectangles thus has
area $O(1/\log N)$. For each fixed $N$ the union of the closures has the same area
because there are finitely many rectangles with null boundaries.
Take open outer approximations of this closed union. Each rectangle
can be slightly enlarged inside such an open set. The inequality
$1-\sqrt{1-t}\le t$ ensures that the corresponding tents contain
all the nodes, and the total mass estimate gives $\calC\gtrsim\log N$.

For the reverse inequality take any subfamily with total area
$A$ and let $V$ be its counting function. Conditional on one
retained rectangle at scale $k$, a hit at scale $k'$ exposes
$|k'-k|$ new sign pairs. These are $X$ digits when $k'>k$
and $Y$ digits when $k'<k$. Thus the total intersection area of
the given rectangle with rectangles at scale $k'$ is at most
a constant times its area divided by $1+|k'-k|$. Summing gives
$\int V^2\dd m\lesssim A\log N$. Cauchy--Schwarz yields
$$
                         A\lesssim m(\{V>0\})\log N.
$$
If all nodes of this subfamily lie in $S(U)$, each point of the
corresponding rectangles has angular distances to their midpoints
at most $t_j/2\le1-\sqrt{1-t_j}$ in the two coordinates.
Enlarging the arcs in the definition of $S(U)$ as in
Section~\ref{poisson} gives $M\one_U\ge1/9$ on the union.
Thus $m(\{V>0\})\lesssim m(U)$, and $\calC\lesssim\log N$.

Theorem~\ref{linear} proves \eqref{sharp} for $d=2$.
If the power in \eqref{cost} were $\theta<2p/(p-2)$, it would imply
$\log N\lesssim_{p}(\log N)^{\theta(1/2-1/p)}$ with exponent less
than one, contradicting the limit through even $N$.
For $d>2$ append zero coordinates. The weights and inner products
are unchanged. The open-set constant also stays unchanged. Indeed,
for an open $U\subset\T^d$ the set
$U'=\{\zeta\in\T^2:\{\zeta\}\times\T^{d-2}\subset U\}$ is open
by compactness, and $m(U')\le m(U)$. Every tent containing such
a node must use full circles in the added coordinates, so its
first two coordinates lie in $S(U')$. The reverse comparison
uses $U=U'\times\T^{d-2}$. This completes Theorem~\ref{main}.

In particular, if the finite exponents $p_N>2$ tend to two, then
both $K_{p_N}(\Lambda_N)$ and $L_{p_N}(\Lambda_N)$ stay bounded
if and only if
$$
                   \sup_N(p_N-2)\log\log N<\infty .
$$
Indeed \eqref{linnear} applies with a fixed $p_*$ above all
$p_N$, and the logarithm of $(\log N)^{1/2-1/p_N}$ equals
$(p_N-2)\log\log N/(2p_N)$. If $(p_N-2)\log\log N\to\infty$,
both costs tend to infinity.

\Needspace{21\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}